\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[width=150mm,height=231mm,footskip=11mm]{geometry}
\usepackage{microtype}
\usepackage[unicode,hidelinks]{hyperref}
\hypersetup{pdftitle={Sharp coefficient Bautin bounds for integral zero-cycles},
  pdfauthor={Kevin Cui}}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\C}{\mathbb C}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\newcommand{\B}{\mathcal B}
\newcommand{\D}{\mathcal D}
\newcommand{\A}{\mathcal A}
\newcommand{\ind}{\mathbf 1}
\newcommand{\cont}{\operatorname{cont}}
\newcommand{\bc}{b_{\mathrm{coeff}}}
\newcommand{\eps}{\varepsilon}
\newcommand{\spn}{\operatorname{span}}
\newcommand{\dd}{\mathrm d}
\newcommand{\doi}[1]{\unskip\newline\mbox{\href{https://doi.org/#1}{\textup{doi:}\nolinkurl{#1}}}}
\newcommand{\arxiv}[1]{\mbox{\href{https://arxiv.org/abs/#1}{\textup{arXiv:}\nolinkurl{#1}}}}

\begin{document}
\begin{center}
  {\LARGE\bfseries Sharp coefficient Bautin bounds\\[3pt]
    for integral zero-cycles\par}
  \vspace{0.85em}
  {\large Kevin Cui\par}
\end{center}
\begin{abstract}
For a fixed complex polynomial \(f\) of degree \(d\ge2\), we study the ideal
generated by the Taylor coefficients in the level variable of the Melnikov
functions of \(f+\eps g\). We vary the coefficients of \(g\) subject to
\(\deg g\le n\). For every \(n\ge1\), the maximum stabilization index over
integral zero-cycles equals the largest degree of a right factor \(h\) in a
decomposition \(f=F\circ h\) with \(\deg F>1\). The same maximum is attained
as a first nonzero order with \(g(x)=x\). In degree \(d\) the sharp bound is
\(d/p(d)\), where \(p(d)\) is the least prime divisor of \(d\). We prove ideal
equality before taking radicals by applying Newton identities to signed
generators of rational monodromy subspaces. We also give finite polynomial
generators and a cycle for which the two indices differ.
\end{abstract}

\section{The problem and the sharp bounds}\label{sec:intro}

How many terms of the displacement of a zero-cycle generate all the
conditions for a center? Bravo, Marde\v{s}i\'c, Novikov and Pontigo-Herrera
ask for a uniform bound in Problem~8.4 of \cite{BMNP}. We specify how a
function of the level gives an ideal in the perturbation parameters. This
choice matters even for a quadratic phase.

Fix \(f\in\C[x]\) of degree \(d\ge2\), a regular value \(t_0\), and the \(d\)
local inverse branches \(z_0(t),\ldots,z_{d-1}(t)\) there. An integral
zero-cycle is a vector in
\[
 Z_f=\Bigl\{c\in\Z^d:\ \sum_{j=0}^{d-1}c_j=0\Bigr\},
\]
with \(c_j\) attached to \(z_j\). Fix a finite integer \(n\ge1\) and put
\[
 R=\C[a_0,\ldots,a_n],\qquad g(x)=\sum_{i=0}^n a_i x^i .
\]
The notation \(g_a\) denotes a specialization at \(a\in\C^{n+1}\).
For each such choice, the implicit function theorem supplies branches
\(z_j(t,\eps)\) of \(f(x)+\eps g(x)=t\) issuing from \(z_j(t)\). If the
degree increases, the extra roots receive weight zero, as in
\cite[\S1.1]{BMNP}. Define the displacement and the power sums by
\begin{equation}\label{eq:displacement}
 \Delta_c(t,\eps)=\sum_j c_j f(z_j(t,\eps))
    =\sum_{k\ge1}M_{c,k}(t)\eps^k,\qquad
 S_{c,k}(t)=\sum_j c_j g(z_j(t))^k .
\end{equation}
Here and below identities in \(t\) are identities of germs. Each \(M_{c,k}\)
is homogeneous of degree \(k\) in the parameters, as shown in
Lemma~\ref{lem:inversion}.

For a germ \(H=\sum_{\ell\ge0}H_\ell(a)(t-t_0)^\ell\) polynomial in the
parameters, write
\[
 \cont(H)=(H_\ell:\ell\ge0)\subset R,\qquad
 \B_N=\sum_{k=1}^{N}\cont(M_{c,k}),\qquad
 \B_\infty=\sum_{k\ge1}\cont(M_{c,k}).
\]
We take \(\B_0=(0)\). For this ordinary coefficient ideal let
\[
 \bc(f,c,n)=\min\{N\ge0:\B_N=\B_\infty\}.
\]
Noetherianity gives finiteness. Equality at two consecutive stages alone
does not define stabilization. Continuation of the labeled cycle preserves
each ideal, as proved in Section~\ref{sec:power}.

A specialization is a \emph{center} if \(\Delta_c\equiv0\) there. Otherwise
write \(\nu(f,c,g_a)=\min\{k\ge1:M_{c,k}(\,\cdot\,;a)\not\equiv0\}\).
Set
\[
 \lambda(f,c,n)=\max_{\substack{a\in\C^{n+1}\\\Delta_c(\,\cdot\,,\,\cdot\,;a)
                         \not\equiv0}}\nu(f,c,g_a),
\]
taking an empty maximum to be zero throughout. Then
\begin{equation}\label{eq:rad}
 \lambda(f,c,n)=\min\{N\ge0:\sqrt{\B_N}=\sqrt{\B_\infty}\}
 \ \le\ \bc(f,c,n).
\end{equation}
Indeed, \(V(\B_N)\) consists exactly of the specializations killing the
first \(N\) germs. Thus \(V(\B_N)=V(\B_\infty)\) precisely when all
noncenters have first nonzero order at most \(N\). Apply the Nullstellensatz.

Allowing linear \(h\), set
\[
 r(f)=\max\{\deg h:f=F\circ h,\ F,h\in\C[x],\ \deg F>1\},
 \qquad q_*=\frac d{r(f)} .
\]
Thus \(q_*\) is the smallest possible outer degree greater than one.

\begin{theorem}[Fixed phase]\label{thm:fixed}
For each \(f\) as above and every finite \(n\ge1\),
\begin{equation}\label{eq:main}
 \max_{c\in Z_f}\bc(f,c,n)
   =\max_{c\in Z_f}\lambda(f,c,n)=r(f).
\end{equation}
One cycle and the linear perturbation \(g=x\) attain both bounds
simultaneously for every such \(n\).
\end{theorem}

In particular, one order suffices for an indecomposable phase. The two
numbers in \eqref{eq:rad} can be different for a prescribed cycle. For
\(f=x^{12}\) and \(n=4\), Example~\ref{ex:separation} gives
\(\lambda=2\) and \(\bc=3\).
For \(n=0\) only constant perturbations occur and the displacement vanishes.

\begin{corollary}[Degree bounds]\label{cor:degree}
Let \(p(d)\) be the least prime divisor of \(d\). For fixed \(d\ge2\) and
\(n\ge1\), the maximum of either index over \(\deg f=d\) and \(c\in Z_f\)
is \(d/p(d)\). A given \(f\) attains this maximum over cycles exactly when
it has a decomposition of outer degree \(p(d)\). For \(m\ge2\) the maximum
of either index over \(2\le\deg f\le m\), \(c\in Z_f\), with \(n=m\), is
\(\lfloor m/2\rfloor\).
\end{corollary}
\begin{proof}
The outer degree divides \(d\), hence \(q_*\ge p(d)\), with equality for
\(f=x^d\). Apply Theorem~\ref{thm:fixed}. In the degree box use
\(d/p(d)\le d/2\) and take the largest even \(d\le m\). More generally,
\(f=x^{2s}\), \(c_j=(-1)^j\) in cyclic order and \(g=x\) realize every first
nonzero order \(1\le s\le\lfloor m/2\rfloor\), by summing a geometric progression.
\end{proof}

\paragraph{Scope and previous results.}
The phase varies only in the outer maximum of Corollary~\ref{cor:degree}.
The coefficient ring for each ideal contains just the parameters of \(g\).
Problem~8.4 of \cite{BMNP} states an ideal chain without spelling out the
extraction of scalar coefficients. The corollary answers the problem
under the convention above. The estimate concerns stabilization alone.
Numbered references to results in papers with arXiv versions below use
those versions.

The tangential problem and its cyclotomic tests were studied in
\cite{ABM}. The composition theorem of \cite[Theorem~A]{ABCM} characterizes
centers. A description of the center set determines the radical in
\eqref{eq:rad}, leaving open the generation of the ordinary ideal.
The anonymous manuscript \cite[\S6]{Anon} already uses the coefficient
convention above. It proves the bound \(d-1\) by Cayley--Hamilton, gives
sharpness for complex weights, and exhibits the integral lower bound
\(d/p(d)\). We recall its analytic reduction with proofs.
Our first step beyond that bound is a matching upper bound for integral
weights, using the cyclic group alone. We then use the rational
decomposition of Pakovich and Muzychuk \cite{PM} to identify the exact
maximum for each phase. The key estimate distinguishes a single summand
that can contribute a new generator at order \(r(f)\).

\section{Power sums and ordinary ideals}\label{sec:power}

We use the analytic reduction of \cite[Proposition~6.1 and
\S\S6.1--6.2]{Anon}. For this section, the identities for sums make sense
for any complex weight vector of total weight zero. Write \(D=\dd/\dd t\).

\begin{lemma}[Inversion]\label{lem:inversion}
For all \(k\ge1\),
\begin{equation}\label{eq:inverse}
 M_{c,k}=\frac{(-1)^k}{k!}D^{k-1}S_{c,k}.
\end{equation}
\end{lemma}
\begin{proof}
Fix a parameter value and a branch, and put \(G(w)=g(z_j(w))\).
Then \(u=f(z_j(t,\eps))\) solves \(u+\eps G(u)=t\) near \(t\).
On a small circle about \(t\) in the branch domain, take \(\eps\) small
enough that \(|\eps G(w)|<|w-t|\). Then \(w-t+\eps G(w)\) has just
one enclosed zero by Rouch\'e's theorem. On the circle define
\(L(w)=\log(1+\eps G(w)/(w-t))\) by the convergent series at \(1\).
The residue theorem applied to the logarithmic derivative of the ratio,
followed by integration by parts, gives
\[
 u-t=\frac1{2\pi i}\oint w\,\dd L(w)
   =-\frac1{2\pi i}\oint L(w)\,\dd w .
\]
Termwise integration and Cauchy's formula give the coefficient
\((-1)^k D^{k-1}(G^k)/k!\). Summing with weights \(c_j\) proves
\eqref{eq:inverse}. The right side is polynomial in the parameters and
the calculation applies at every specialization.
\end{proof}

Let \(G_f\) be the permutation group on the branches obtained by continuation
along loops in the complement of the finite critical values, based at
\(t_0\). It contains a full cycle \(T\). Indeed, putting \(t=u^d\) and
\(x=uv\) in \(f(x)=t\) gives at \(1/u=0\) the equation \(a v^d=1\), where
\(a\ne0\) is the leading coefficient of \(f\). The \(d\) simple solutions
lift analytically, and a turn of \(t\) on a large circle permutes the leading
terms cyclically. Fix a path to that circle and label so that \(T\) sends
\(j\) to \(j+1\bmod d\). Permutations act on weights by moving the weight
at \(j\) to the new position of \(j\).

\begin{lemma}[Content and the orbit]\label{lem:content}
For all \(k\ge1\) and \(\sigma\in G_f\),
\[
 \cont(M_{c,k})=\cont(S_{c,k})=\cont(S_{\sigma c,k}).
\]
These ideals are unchanged on transporting the cycle to a different
regular base point. If a set \(L\) spans
\(\spn_{\C}\{\sigma c:\sigma\in G_f\}\), then
\begin{equation}\label{eq:span}
 \cont(M_{c,k})=\sum_{v\in L}\cont(S_{v,k}).
\end{equation}
The last identity also holds with the orbit of any subgroup in place of
the full orbit.
\end{lemma}
\begin{proof}
If \(H=\sum_{i=1}^s b_i(a)u_i(t)\) with linearly independent complex
germs \(u_i\), then \(\cont(H)=(b_1,\ldots,b_s)\). Indeed, the rows of
Taylor coefficients of the \(u_i\) span \(\C^s\), since a vector annihilated
by every row gives an identically zero linear combination. This also
proves that an injective complex linear map on the finite span of the
germs preserves content. Continuation is injective by reversing the path.

Every power \(D^j\), \(j\ge1\), is injective on the space of germs
\(\sum_i c_i P(z_i(t))\), \(P\in\C[x]\). A germ killed by it is polynomial
in \(t\), hence unchanged by all powers of \(T\). The average of these
continuations is zero because \(\sum_i c_i=0\). The original germ is
therefore zero. The coefficient functions of \(S_{c,k}\) in its parameter
monomials belong to this space. Applying the preceding content observation
to \eqref{eq:inverse} gives the first equality. Continuation gives the
second. Finally, the power sums are linear in the weights, so expanding
each spanning family in terms of the other proves \eqref{eq:span}.
\end{proof}

For an integral weight vector \(v\) of sum zero put
\(\mu(v)=\sum_{v_j>0}v_j=\frac12\sum_j|v_j|\). The next lemma turns a
bound on this integer into a statement about ideals.

\begin{lemma}[Newton identities in the quotient]\label{lem:newton}
Suppose \(I\subset R\) is an ideal, \(v\) is integral of sum zero and
\(\cont(S_{v,k})\subset I\) for \(1\le k\le\mu(v)\). Then
\(\cont(S_{v,k})\subset I\) for all \(k\ge1\).
\end{lemma}
\begin{proof}
The case \(v=0\) is immediate. Put \(m=\mu(v)>0\). In the ring
\[
 A=(R/I)[[t-t_0]]
\]
form two lists of \(m\) elements from the images of \(g(z_j(t))\), with
multiplicities \(\max(v_j,0)\) and \(\max(-v_j,0)\), respectively.
The first \(m\) power sums agree by hypothesis. For each list let \(p_j\)
denote the power sums and \(e_j\) the elementary symmetric functions.
Newton's identities
\[
 j e_j=\sum_{i=1}^j(-1)^{i-1}e_{j-i}p_i,\qquad e_0=1,
 \qquad 1\le j\le m,
\]
give the same \(e_j\) for both lists, since positive integers are units
in a nonzero complex algebra. The case \(I=R\) is trivial. Each entry
satisfies the common monic equation with coefficients
\(1,-e_1,\ldots,(-1)^m e_m\). Multiplying by its \((k-m)\)-th power and
summing yields, for \(k>m\),
\[
 p_k=\sum_{i=1}^m(-1)^{i-1}e_i p_{k-i}.
\]
Induction proves equality at every order in \(A\), which is precisely the
claimed coefficient containment. No matching of roots in a possibly
nonreduced ring is required.
\end{proof}

In particular, if a monodromy orbit span has integral generators
\(v\) with \(\mu(v)\le b\), then \(\B_b=\B_\infty\). Apply
Lemma~\ref{lem:newton} with \(I=\B_b\) to the generators using
\eqref{eq:span}, then use \eqref{eq:span} again. A difference of two
distinct branches has index one for \(n\ge1\), since \(g=x\) gives
a nonzero first coefficient.

\section{The integral bound from the cycle at infinity}\label{sec:cyclic}

Here only \(T\) is needed. Associate to a weight vector \(c\) the polynomial
\(C(X)=\sum_{j=0}^{d-1} c_jX^j\) modulo \(X^d-1\). For integral \(c\) let
\[
 \mathcal S(c)=\{q\mid d:\ C(\xi)\ne0\ \text{for some primitive
 \(q\)-th root }\xi\}.
\]
Irreducibility of the cyclotomic polynomial over \(\Q\) makes this
equivalent to nonvanishing at every primitive \(q\)-th root. Total weight
zero excludes \(q=1\). Write \(\omega(q)\) for the number of distinct
prime divisors of \(q\).

\begin{proposition}\label{prop:cyclic}
For each integral zero-cycle in the cyclic labeling,
\begin{equation}\label{eq:cyclic}
 \bc(f,c,n)\le
 \max_{q\in\mathcal S(c)} 2^{\omega(q)-1}\frac d q
 \le \frac d{p(d)}.
\end{equation}
\end{proposition}
\begin{proof}
Multiplication by \(X\) represents \(T\). Evaluation at all \(d\)-th roots
of unity identifies \(\C[X]/(X^d-1)\) with a product of copies of \(\C\).
Thus the span of the shifts of \(C\) consists of all functions supported
where \(C\) is nonzero. For \(q\in\mathcal S(c)\) take
\begin{equation}\label{eq:cuboid}
 A_q(X)=\left(\sum_{j=0}^{d/q-1}X^{jq}\right)
       \prod_{\substack{\ell\mid q\\\ell\ \mathrm{prime}}}(1-X^{q/\ell})
          \pmod{X^d-1}.
\end{equation}
The product is a classical cuboid polynomial in the terminology of
\cite[Definition~5.4]{LL}. The first factor restricts the support to
\(q\)-th roots of unity. On these roots the product vanishes precisely
at the nonprimitive ones. Hence the shifts of all the \(A_q\) together
span the shifts of \(C\).

The subset sums of \(q/\ell\) are distinct modulo \(q\). Indeed, modulo
the full power of \(\ell\) dividing \(q\), only the summand \(q/\ell\)
can be nonzero. One can therefore read off membership of each prime
in the subset. After repetition over \(d/q\) periods, each sign occurs
\(2^{\omega(q)-1}d/q\) times, and all nonzero coefficients are \(1\) or
\(-1\). Lemmas~\ref{lem:content} and~\ref{lem:newton} yield the first
inequality. The second follows from
\(q\ge p(d)2^{\omega(q)-1}\).
\end{proof}

For clarity, the integral example of \cite[\S6.4]{Anon} already attains
the second bound. Take \(f=x^d\), \(z_j=\zeta^jt^{1/d}\) with
\(\zeta=\exp(2\pi i/d)\), \(p=p(d)\), \(c_j=p\ind_{p\mid j}-1\), and
\(g=x\). Geometric summation gives
\[
 S_{c,k}=0\quad (1\le k<d/p),\qquad
 S_{c,d/p}=d\,t^{1/p}.
\]
Differentiation in \eqref{eq:inverse} preserves nonvanishing here.
Consequently the degree bound, including its sharpness for every \(n\ge1\),
is independent of the representation theorem used below.

\section{The fixed phase and its monodromy}\label{sec:fixed}

For \(q\mid d\) let \(V_q\subset\Q^d\) consist of vectors constant on
each residue class modulo \(q\), and put
\[
 \D=\{q\mid d: V_q\ \text{is invariant under }G_f\}.
\]
The equalities of coordinates shared by all vectors in \(V_q\) recover
the partition into residue classes. Thus invariance is equivalent to
preservation of that partition as a system of blocks. Every invariant
partition has this form, since translation by \(1\) preserves it and the
class of \(0\) is then a subgroup of \(\Z/d\Z\). The set \(\D\) contains
\(1,d\) and is closed under gcd and lcm. Indeed, the equivalence relation
generated by two such relations and their intersection correspond to the
sum and the intersection of the two subgroups, respectively.

\subsection{Blocks and right factors}

We record the polynomial form of the correspondence in
\cite[\S3.3]{GP}, including a direct proof for later use.

\begin{lemma}\label{lem:blocks}
An integer \(q\mid d\) belongs to \(\D\) precisely when
\(f=F_q\circ h_q\) for polynomials of degrees \(q\) and \(d/q\),
respectively. For this \(q\) the right factor is unique up to an invertible
affine change of its values. In particular \(q_*=\min(\D\setminus\{1\})\).
\end{lemma}
\begin{proof}
A decomposition gives \(q\) blocks by equality of \(h_q\)-values. Over a
regular value of \(f\), all \(q\) outer roots are distinct and each gives
\(d/q\) distinct inner roots, by the chain rule. Continuation preserves
the partition.

Conversely let the blocks have size \(r_0=d/q\). If \(\Sigma\) is the set
of finite critical values of \(f\), define on \(f^{-1}(\C\setminus\Sigma)\)
\[
 h(x)=\prod_{y\ \text{in the block of }x\text{ over }f(x)} y .
\]
The invariant partition transports consistently to every regular fiber.
In particular a loop in the \(x\)-domain gives a permutation fixing \(x\)
and preserving its block. Hence the product is single-valued and
holomorphic. At the finitely many deleted points all factors stay bounded,
so the singularities are removable. As \(|x|\to\infty\), the ratios
\(y/x\) for the roots of \(f(y)=f(x)\) approach the set of distinct
\(d\)-th roots of unity, one near each, by the simple-root equation
at \(1/x=0\). Thus \(|h(x)|/|x|^{r_0}\) tends to \(1\). The entire
function \(h\) is a polynomial of degree exactly \(r_0\).
Its value on one block cannot be repeated on another, by the degree.

For any nonconstant polynomial \(h\) of degree \(r_0\), every polynomial
\(P\) has a unique expansion
\begin{equation}\label{eq:division}
 P(x)=\sum_{j=0}^{r_0-1} x^j H_j(h(x)),\qquad H_j\in\C[x].
\end{equation}
The polynomials \(x^jh(x)^i\), \(i\ge0\), \(0\le j<r_0\), have pairwise
distinct degrees exhausting the nonnegative integers. If \(P\) is
constant on infinitely many full fibers of \(h\) with distinct roots,
then \(H_j=0\) for \(j>0\). Indeed, for each such fiber the right side
with \(h(x)\) fixed is constant at \(r_0\) points and has degree less
than \(r_0\). Applying this to \(f\) gives the decomposition. A second
right factor of the same degree gives the same partition by the full
cycle. Applying the argument to it gives a polynomial in \(h\), necessarily
affine of degree one.
\end{proof}

\subsection{Rational summands and short integral generators}

For \(q\in\D\) let \(q_1,\ldots,q_s\) be the maximal proper divisors
of \(q\) \emph{within \(\D\)}, ordered by divisibility. Set
\[
 U_q=V_q\cap\bigcap_{i=1}^s V_{q_i}^{\perp}
\]
using the ordinary dot product. For \(q=1\), \(U_1=V_1\). We use
Pakovich--Muzychuk \cite[Theorem~3.1]{PM}, also stated in
\cite[Theorem~3.1]{GP}. For a permutation group containing a full cycle,
the \(U_q\) are mutually orthogonal, every irreducible rational invariant
subspace is one of them, and every rational invariant subspace is a direct
sum of such spaces. In particular a nonzero \(U_q\) is irreducible, since
an irreducible subspace contained in it must coincide with it by
orthogonality. This use of the theorem is over \(\Q\).

Write \(P_q\) for the orthogonal projection onto \(U_q\) and define
\[
 \A(c)=\{q\in\D:\ q>1,\ P_q c\ne0\}.
\]
The rational orbit span of \(c\in Z_f\) is precisely
\(\bigoplus_{q\in\A(c)}U_q\). Indeed it contains \(c\), is a sum of
summands, and is contained in any invariant subspace containing \(c\).
The constant component vanishes. This is the projection form of the
orbit test in \cite[Theorem~3.2]{GP}. Only after identifying this span
do we extend scalars to use Lemma~\ref{lem:content}.

\begin{lemma}\label{lem:signed}
For \(q\in\D\), \(q>1\), put
\[
 m_q=2^{s-1}d/q,
\]
where \(s\) is the number of maximal proper divisors of \(q\) in \(\D\).
Then \(U_q\) is spanned over \(\Q\) by the \(G_f\)-orbit of an integral
vector with \(m_q\) entries of each sign \(1,-1\) and all other entries
zero. Moreover,
\begin{equation}\label{eq:strict}
 m_{q_*}=r(f),\qquad m_q<r(f)\quad(q>1,\ q\in\D,\ q\ne q_*).
\end{equation}
\end{lemma}
\begin{proof}
We have \(s\ge1\). Write \(n_i=q/q_i\). For \(i\ne j\), maximality and
lcm closure give \(\operatorname{lcm}(q_i,q_j)=q\), hence
\(\gcd(n_i,n_j)=1\). With \(e\) the indicator of the class \(0\bmod q\),
take
\[
 v_q=\prod_{i=1}^s(1-T^{q_i})e .
\]
It lies in \(V_q\) and is orthogonal to each \(V_{q_i}\), since
\(T^{-q_i}\) fixes that space pointwise. Distinct subsets give distinct
sums of the \(q_i\) modulo \(q\). Otherwise
\(\sum_i\delta_i/n_i\in\Z\) for some \(\delta_i\in\{0,1,-1\}\) not
all zero. Multiplication by \(\prod_i n_i\) and reduction modulo each
\(n_i\) force all \(\delta_i=0\). Thus the signed translates have disjoint
supports, giving exactly \(m_q\) entries of each sign. Irreducibility now
proves the spanning assertion.

The sole maximal proper divisor of \(q_*\) in \(\D\) is \(1\). For
\(q\ne q_*\) the strict inequality is immediate if \(s=1\). Suppose
\(s\ge2\). Pairwise coprimality gives
\[
 b=\gcd(q_1,\ldots,q_s)=q/\prod_i n_i\in\D .
\]
If \(b>1\) then \(q\ge q_*2^s\). If \(b=1\) then
\(n_j=\gcd_{i\ne j}q_i\) belongs to \(\D\) and is greater than one.
All \(n_j\) are at least \(q_*\). For \(q_*>2\) this gives
\(q\ge q_*^s>q_*2^{s-1}\). For \(q_*=2\) at least one \(n_j\) exceeds
two by coprimality, giving the same strict bound. This proves
\eqref{eq:strict}.
\end{proof}

\begin{remark}
The support size \(2m_q\) is minimal inside \(U_q\). On one period of
length \(q\), every vector in \(U_q\) sums to zero on each coset of
the subgroup generated by \(q_i\), for every \(i\), by orthogonality to
\(V_{q_i}\). These subgroups of orders \(n_i\) form a direct product by
coprimality. On a coset of the product containing a nonzero entry, we
obtain an array whose coordinate lines all sum to zero. It has at least
\(2^s\) nonzero entries. Indeed there are at least two nonzero parallel
slices perpendicular to the last axis, each satisfying the same condition
in \(s-1\) directions, starting with two entries for \(s=1\).
There are \(d/q\) repetitions. This minimality concerns one summand and
need not give the stabilization index of a cycle.
\end{remark}

\subsection{Proof of the fixed-phase theorem}

\begin{proof}[Proof of Theorem~\ref{thm:fixed}]
Lemma~\ref{lem:signed} supplies integral generators of the orbit span of
\(c\). The quotient argument of Section~\ref{sec:power} gives
\begin{equation}\label{eq:active}
 \lambda(f,c,n)\le\bc(f,c,n)\le\max_{q\in\A(c)}m_q\le r(f).
\end{equation}
For equality write \(f=F\circ h\) with \(h\) monic of degree \(r=r(f)\)
and \(\deg F=q_*\), using an affine change if needed. Let \(s_i(t)\)
be the roots of \(F(s)=t\) and \(B_i\) the blocks above them. Choose
\(c=\ind_{B_1}-\ind_{B_2}\) and \(g=x\). Newton's identities for
\(h(x)-s\) show that the sums of the \(k\)-th powers of its roots are
independent of \(s\) for \(1\le k<r\), while the \(r\)-th is \(rs\)
plus a constant. Indeed, only the constant coefficient varies, and
it enters that last identity with multiplier \(-r\). Thus
\[
 S_{c,k}=0\ (1\le k<r),\qquad S_{c,r}=r(s_1-s_2)\not\equiv0 .
\]
By Lemmas~\ref{lem:inversion} and~\ref{lem:content}, the first nonzero
Melnikov order is \(r\), including when \(r=1\). At this parameter point
every element of \(\B_{r-1}\) vanishes and some coefficient of \(M_{c,r}\)
does not. This proves both lower bounds, with the same witness for all
\(n\ge1\).
\end{proof}

\section{Finite generators and the last possible order}\label{sec:finite}

We now give a polynomial procedure for extracting the ideals once the
right factors and the cyclic labeling are known. It also separates the
contributions of different block systems. For \(q\in\D\) let \(E_q\)
average a vector over each residue class modulo \(q\). Then
\begin{equation}\label{eq:orth}
 P_q=E_q-\sum_{\substack{e\in\D,\ e\mid q\\e<q}}P_e .
\end{equation}
In fact \(E_q\) projects onto \(V_q\), which is the orthogonal direct
sum of \(U_e\) over all \(e\in\D\) dividing \(q\). This follows inductively
from the definition of \(U_q\), since every proper divisor in \(\D\)
lies below some maximal proper divisor.

Choose \(f=F_q\circ h_q\) as in Lemma~\ref{lem:blocks}, with \(h_q\)
monic, and put \(r_q=d/q\). On \(R[x]\) define
\begin{equation}\label{eq:polproj}
 \mathcal E_q H(x)=\frac1{r_q}\sum_{h_q(y)=h_q(x)} H(y),\qquad
 \Pi_q H=\mathcal E_q H-\sum_{\substack{e\in\D,\ e\mid q\\ e<q}}\Pi_e H .
\end{equation}
Roots are counted with multiplicity. The sum is polynomial by Newton's
identities, independently of the choice of the right factor within its
affine class. Let \(\cont_x(H)\subset R\) be the ideal of all coefficients
of \(H\) in \(x\).

\begin{theorem}[Polynomial generators]\label{thm:finite}
For every \(c\in Z_f\) and \(k\ge1\),
\begin{equation}\label{eq:finite}
 \cont(M_{c,k})=\sum_{q\in\A(c)}\cont_x(\Pi_q(g^k)).
\end{equation}
For \(N\ge0\), and also for \(N=\infty\), one has
\begin{equation}\label{eq:truncate}
 \B_N=\sum_{q\in\A(c)}
        \ \sum_{k=1}^{\min(N,m_q)}\cont_x(\Pi_q(g^k)).
\end{equation}
\end{theorem}
\begin{proof}
Write \(Y_H=(H(z_j(t)))_j\). On a regular fiber, \eqref{eq:polproj}
gives \(Y_{\mathcal E_q H}=E_q Y_H\) and hence
\(Y_{\Pi_q H}=P_qY_H\). The columns \(P_q e_i\) for the standard basis
vectors \(e_i\) span \(U_q\). Since \(P_q\) is symmetric,
\[
 S_{P_q e_i,k}=(P_q Y_{g^k})_i=(\Pi_q(g^k))(z_i(t)).
\]
Evaluation of a complex polynomial at a nonconstant inverse branch is
injective as a linear map to germs. The content argument in
Lemma~\ref{lem:content} therefore identifies the content on the right
with \(\cont_x(\Pi_q(g^k))\). Taking the columns for all active \(q\)
and applying \eqref{eq:span} proves \eqref{eq:finite}.

For a fixed \(q>1\) the columns can equally be replaced by the orbit
of \(v_q\) from Lemma~\ref{lem:signed}, since the two families span the
same space. Lemma~\ref{lem:newton} applied to that orbit in the quotient by
\(\sum_{j=1}^{m_q}\cont_x(\Pi_q(g^j))\) puts every later coefficient ideal
of this summand in the same sum. Truncating separately for each \(q\)
proves \eqref{eq:truncate}.
\end{proof}

The formula involves only finitely many powers, traces and polynomial
coefficients. In particular, if \(q_*\notin\A(c)\), then
\(\B_{r(f)-1}=\B_\infty\). If \(q_*\in\A(c)\), it gives
\begin{equation}\label{eq:lastideal}
 \B_\infty=\B_{r-1}+\cont_x(\Pi_{q_*}(g^r)),
 \qquad r=r(f).
\end{equation}
This describes the last possible contribution at the level of ideals,
whether or not it is detected by a specialization.

\begin{corollary}[The last Melnikov function]\label{cor:last}
Let \(f=F\circ h\), \(r\), \(s_i\) and \(B_i\) be as in the proof of
Theorem~\ref{thm:fixed}. For a fixed specialized polynomial \(g_a\), put
\[
 w_i=\frac1r\sum_{j\in B_i}c_j,\qquad
 L_k(s)=\sum_{h(y)=s}g_a(y)^k.
\]
Then \(L_k\in\C[s]\), with \(\deg L_k\le\lfloor kn/r\rfloor\).
Suppose \(M_{c,j}(\,\cdot\,;a)\equiv0\) for \(1\le j<r\). Then
\begin{equation}\label{eq:last}
 M_{c,r}(t;a)=\frac{(-1)^r}{r!}D^{r-1}
                \sum_{i=1}^{q_*}w_iL_r(s_i(t)).
\end{equation}
This germ is nonzero exactly when \(w\ne0\) and \(L_r\notin\C[F]\).
If \(w\ne0\) then \(L_j\in\C[F]\) for \(1\le j<r\).
The reduction in the number of branches is strict precisely for \(r>1\).
\end{corollary}
\begin{proof}
Polynomiality follows from symmetry in the roots. For large \(|s|\)
those roots are \(O(|s|^{1/r})\), which gives the degree bound.
By \eqref{eq:finite} and the separate truncations in
\eqref{eq:truncate}, all active summands with \(m_q<r\) vanish at this
specialization at every order. In particular their projected weights
contribute zero to \(S_{c,r}\). By \eqref{eq:strict} only
\(P_{q_*}c=E_{q_*}c\) can remain, since \(E_1 c=0\). Its weight on
\(B_i\) is \(w_i\), proving \eqref{eq:last} by \eqref{eq:inverse}.

For \(w\ne0\) the summand \(q_*\) is active. At any order \(k\),
\(\Pi_{q_*}(g_a^k)=0\) is equivalent to equality of all \(L_k(s_i(t))\),
since \(P_{q_*}=E_{q_*}-E_1\). By \eqref{eq:division} applied to \(F\),
this equality on generic fibers is equivalent to \(L_k\in\C[F]\).
Now \eqref{eq:finite} proves the assertions at orders \(k<r\) and \(k=r\).
Finally \(q_*=d/r\).
\end{proof}

More generally, assume the first \(k-1\) germs vanish. By the separate
truncations, the weight in \(S_{c,k}\) can then be replaced by the sum
of \(P_q c\) over active \(q\) with \(m_q\ge k\). Using \(E_q c\) instead
can count a component twice.

\section{Individual cycles and changes of convention}\label{sec:examples}

\begin{example}[Three phases of degree six]\label{ex:six}
The phases \(x^6-x\), \(x^6-x^2\) and \(x^6\) have \(r(f)=1,2,3\),
respectively. Indeed, a monic sextic with a cubic right factor is a
square of a monic cubic plus a constant, by completing the square.
For the first two phases the coefficients of \(x^5,x^4,x^3\) force
the cubic to be \(x^3\), which is impossible. A quadratic right factor
would make the phase even about some point. The missing \(x^5\) term
forces that point to be zero, excluding the first phase. The other two
factor through \(x^2\) and \(x^3\), respectively.

For the middle phase take \(h=x^2\), \(F(s)=s^3-s\), \(n=2\), and the
difference of the indicators of two blocks. The trace of \(g\) on
\(h(x)=s\) is \(2(a_0+a_2s)\). Modulo \(a_2\) the trace of \(g^2\) is
\(2(a_0^2+a_1^2 s)\). Since the two outer branches differ as germs,
Lemma~\ref{lem:content} gives
\[
 \B_1=(a_2),\qquad \B_\infty=\B_2=(a_2,a_1^2).
\]
The final ideal is nonradical even though both indices equal two.
\end{example}

For \(f=x^d\) use the branches of Section~\ref{sec:cyclic}. For any
\(k\ge1\) one has
\begin{equation}\label{eq:filter}
 \cont(M_{c,k})=
 ([x^u]g(x)^k:\ 0\le u\le kn,\ C(\zeta^u)\ne0).
\end{equation}
Indeed, expanding \(S_{c,k}\) gives the coefficients
\(C(\zeta^u)[x^u]g^k\) against distinct powers \(t^{u/d}\), which are
linearly independent as germs by the substitution \(t=v^d\).
Apply Lemma~\ref{lem:content}. This extends the monomial test of
\cite[Proposition~7.3]{ABM} to parameter content at each order.

\begin{example}[Different indices for one cycle]\label{ex:separation}
Take \(d=12\), \(n=4\) and
\[
 c=(4,1,-3,-2,1,1,0,1,1,-2,-3,1).
\]
In fact \(c_j=\sum_{u\in K}\zeta^{-uj}\), where
\(K=\{2,3,9,10\}\). Thus \(C(\zeta^u)=12\) for \(u\bmod12\in K\)
and zero otherwise. Formula~\eqref{eq:filter} gives
\begin{align*}
 \B_1&=(a_2,a_3),\\
 \B_2&=(a_2,a_3,a_1^2),\\
 \B_3&=(a_2,a_3,a_1^2,a_1a_4^2)=\B_\infty .
\end{align*}
Indeed, modulo \(\B_1\) only \(a_0+a_1x+a_4x^4\) remains, and the square
contributes \(a_1^2\) at exponent \(2\). Modulo \(\B_2\) the cube contributes
\(3a_1a_4^2\) at exponent \(9\), with no other surviving selected term.
This monomial is outside \(\B_2\) by divisibility. Modulo \(\B_3\) a term
in any power either has exponent divisible by \(4\) or, if it contains
one \(a_1\), has exponent \(1\) or \(5\). None is selected. Hence
\[
 \bc(x^{12},c,4)=3,\qquad \lambda(x^{12},c,4)=2.
\]
For the second equality, \(\sqrt{\B_2}=\sqrt{\B_\infty}=(a_1,a_2,a_3)\)
and \(g=x\) has first nonzero order two. Equivalently the last generator survives
in the quotient by \(\B_2\) as a nonzero element of square zero.
\end{example}

\begin{example}[Overlapping block averages]\label{ex:overlap}
Let \(f=x^8\), \(c=(1,-1,0,0,1,-1,0,0)\), \(n\ge3\) and
\(g_a=x+x^3\). The active summands are \(U_2,U_4\), since \(E_4c=c\),
\(E_2c\ne0\) and \(E_2c\ne c\). Direct evaluation gives
\[
 S_{c,1}=0,\qquad
 S_{c,2}=2(1-i)t^{1/4}+8t^{1/2}+2(1+i)t^{3/4}.
\]
Here \(S_{E_2c,2}=8t^{1/2}\). Using \(E_4c+E_2c\) would count this term
twice, whereas \eqref{eq:orth} gives
\(P_4c=E_4c-E_2c\) and \(P_2c=E_2c\).
\end{example}

\paragraph{Complex weights.}
Both orbit arguments use rationality. Clearing denominators extends the
bounds to rational weights, and a common nonzero scalar changes no ideal. For unrestricted
complex weights the example of \cite[\S6.4]{Anon} with \(f=x^d\),
\(c_j=\zeta^j\) and \(g=x\) has first nonzero order \(d-1\).
Only the frequency \(-1\bmod d\) survives. For \(d>2\) this exceeds
\(d/p(d)\).

\paragraph{Evaluation at one level.}
Let \(s\ge1\), \(f=x^2\), \(c=(1,-1)\), \(t_0=1\), choose the branches
\(\sqrt t,-\sqrt t\) with \(\sqrt1=1\), and take
\(g_a=1+x(x^2-1)^s\). For every \(k\ge1\),
\[
 S_{c,k}=(1+\sqrt t(t-1)^s)^k-(1-\sqrt t(t-1)^s)^k
        =2k(t-1)^s+O((t-1)^{s+1}).
\]
By \eqref{eq:inverse}, \(M_{c,k}(1;a)=0\) for \(1\le k\le s\), while
\(M_{c,s+1}(1;a)=2(-1)^{s+1}\). Yet \(M_{c,1}(\,\cdot\,;a)\) is nonzero
as a germ. In the ring of parameters using only evaluations at \(1\),
or in the local analytic ring at \((1,a)\) using the functions themselves,
evaluation at this point separates the last generator even from the
radical of the preceding ideal. Thus with \(n=2s+1\) these conventions
can require at least \(s+1\) orders, even though the ordinary coefficient
index here is one.

\paragraph{Use of AI.}
OpenAI Codex assisted with mathematical development, preparation of
the manuscript, and computational checks. The general results rely
on the proofs in the text.

\end{document}